\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.16in,top=1.08in,bottom=1.09in]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Rational degree Tur\'an densities and exact extremal functions},pdfauthor={Tom Light}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\newcommand{\F}{\mathcal F}
\newcommand{\T}{\mathcal T}
\newcommand{\B}{\mathcal B}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\eps}{\varepsilon}

\newcommand{\poly}{\preccurlyeq}
\newcommand{\abs}[1]{\left|#1\right|}
\title{\LARGE\bfseries Rational degree Tur\'an densities and\\[2pt] exact extremal functions}
\author{Tom Light}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
We prove a conjecture of Tang and Zhou. For every $k>\ell\ge2$, every rational number in $[0,1)$ is the minimum $\ell$-degree Tur\'an density of a finite family of $k$-graphs. For fixed $k$, the order of each forbidden graph is polynomial in the denominator of the density. For the families we construct, we determine the extremal function and describe all extremal graphs beyond a polynomial threshold. The function is a quasi-polynomial whose least period is the number of colors in the construction. The proof uses a cyclic coloring with two levels. A stability estimate forces a small set of vertices to have a unique coloring up to symmetry. This makes it possible to combine local colorings into a coloring of the whole graph.
\end{abstract}

\section{Introduction}
Let $k>\ell\ge2$ be integers and put $h=k-\ell$. A $k$-graph is a finite simple $k$-uniform hypergraph. For an $\ell$-set $R$ of vertices of $H$, write $d_H(R)$ for the number of edges containing $R$. The minimum $\delta_\ell(H)$ is taken over \emph{all} such sets. Given a family $\F$ of $k$-graphs, each with at least one edge, define
\begin{equation}\label{density}
 \ex_\ell(n,\F)=\max_{\substack{|V(H)|=n\\H\ \F\text{-free}}}\delta_\ell(H),
 \qquad
 \gamma_\ell^{(k)}(\F)=\lim_{n\to\infty}
 \frac{\ex_\ell(n,\F)}{\binom{n-\ell}{h}} .
\end{equation}
Here $\F$-free means containing no member of $\F$ as a subgraph. The limit exists by Lo and Markstr\"om \cite[Proposition 1.5]{LM}. For finite orders we use the factor $h!/n^h$ since it gives an exact probability when the $h$ additional vertices are drawn independently with replacement.

Mubayi and Zhao \cite[Theorem 1.6 and Proposition 3.1]{MZ} proved that finite families give a dense set of codegree densities. Lo and Markstr\"om \cite[Theorem 1.7 and Corollary 2.5]{LM} obtained density throughout the range $2\le\ell<k$. Exact realization is more restrictive. Gao, Pikhurko, Rong and Sun \cite[Theorem 1.1]{GPRS} realized every rational value in $[0,1)$ for $\ell=k-1$. Tang and Zhou \cite[Theorem 1.1]{TZ} extended this to $\ell>k/2$ and asked whether the restriction on $\ell$ could be removed. Our first result answers their question.

\begin{theorem}\label{realization}
For every $k>\ell\ge2$ and every rational $\alpha\in[0,1)$ there is a nonempty finite family $\F$ of $k$-graphs with $\gamma_\ell^{(k)}(\F)=\alpha$. If $\alpha=a/D>0$ in lowest terms, every member can be taken to have at most $D^{C_k}$ vertices, where $C_k$ depends only on $k$.
\end{theorem}

This proves Conjecture 6.1 of Tang and Zhou \cite[p.~15]{TZ}. The polynomial bound concerns the order of each member. The number of members can be much larger. The case $\alpha=0$ follows by forbidding a single edge. Henceforth $0<a<D$ and $\gcd(a,D)=1$.

Two related results clarify the role of finiteness. Li and Liu \cite[Theorem 1.3]{LL} realize every real value simultaneously for minimum degree and a density defined by separate restrictions on the root vertices, allowing an arbitrary forbidden family. Xiao and Yang \cite[Theorem 1.1]{XY} prove denseness for a single forbidden graph when $\ell\ge4$, and when $\ell\in\{2,3\}$ and $k$ is sufficiently large. Exact realization by a single graph is a separate question \cite[Section 6]{TZ}.

\subsection{The extremal graphs}
A \emph{template} $\T$ on a set $C$ of $q$ colors specifies the allowed multisets of $k$ colors. A coloring $\chi:V(H)\to C$ is valid if the colors on every edge form an allowed multiset. The \emph{complete host} $K_\chi$ consists of all allowed $k$-sets on this vertex set. Write
\begin{equation}\label{forbidden}
 \F(\T,N)=\{F: |V(F)|\le N,\ F\text{ has no valid }\T\text{-coloring}\},
\end{equation}
taking one representative per isomorphism class. A graph avoids \eqref{forbidden} precisely when every induced subgraph on at most $N$ vertices admits a valid coloring.

A template automorphism is a permutation of $C$ preserving the allowed multisets. We call an $\ell$-set a \emph{root}. It is pure if all its vertices have the same color, and mixed otherwise. Let $P_c(v_1,\ldots,v_h)$ indicate that $\ell$ copies of $c$ together with $v_1,\ldots,v_h$ form an allowed multiset. For any vector $x$ indexed by $C$, put
\begin{equation}\label{scores}
 f_c(x)=\sum_{v_1,\ldots,v_h\in C}P_c(v_1,\ldots,v_h)x_{v_1}\cdots x_{v_h}.
\end{equation}
In our templates a successful pure completion always uses distinct colors, all different from $c$. For class sizes $b_c=|\chi^{-1}(c)|$, the degree in $K_\chi$ of every pure root of color $c$ is therefore exactly $f_c(b)/h!$. Write $u$ for the uniform probability vector on $C$.

\begin{theorem}\label{structure}
There are a template $\T$ and positive integers $q=|C|,N,R_0,n_0\le D^{C_k}$ with the following properties. Let $\F=\F(\T,N)$ and $M(n)=\ex_\ell(n,\F)$. For every $n\ge n_0$,
\begin{equation}\label{sandwich}
 \alpha-\frac{2hq}{n}\le\frac{h!M(n)}{n^h}\le\alpha,
 \qquad
 \frac{h!M(n)}{n^h}=\alpha\ \Longleftrightarrow\ q\mid n .
\end{equation}
Every $\F$-free graph satisfying $h!\delta_\ell(H)/n^h\ge\alpha-2hq/n$ has a valid coloring. In every such coloring $|b_c-n/q|\le R_0$ for all $c$.

For $0\le j<q$ set
\[
 \mathcal D_j=\{d\in(\Z-j/q)^C:\ \textstyle\sum_c d_c=0,\ \|d\|_\infty\le R_0\}.
\]
If $n\equiv j\pmod q$, then
\begin{equation}\label{formula}
 M(n)=\frac1{h!}\max_{d\in\mathcal D_j}\min_{c\in C} f_c(nu+d).
\end{equation}
For $n\ge n_0$, $M(n)$ is a polynomial on each residue class modulo $q$, and $q$ is the least such period. For $h=1$ it is $\lfloor\alpha n\rfloor$.

All extremal graphs are obtained by choosing a maximizing vector in \eqref{formula}, forming the complete host with those class sizes, and deleting an edge set $J$ subject to
\begin{equation}\label{delete}
 d_J(S)\le d_{K_\chi}(S)-M(n)\qquad\text{for every $\ell$-set $S$}.
\end{equation}
When $q\mid n$, all classes have size $n/q$, every allowed edge containing a pure root is present, and the coloring is unique up to an automorphism of $\T$.
\end{theorem}

Thus one can determine the eventual extremal value on each residue class by comparing finitely many explicit polynomials. The comparison involves bounded deviations from equal class sizes. Section~\ref{example} gives a case where rounding each outer class to one of the two nearest integers misses the optimum.

Theorem~\ref{realization} follows from Theorem~\ref{structure} since $h!\binom{n-\ell}h/n^h\to1$. The main issue is to pass from the local colorings in \eqref{forbidden} to a single coloring. We first construct a template whose pure degrees determine the color proportions. We then find a small subgraph whose coloring can be fixed in every local extension. With these colors fixed, the degree bound leaves only a bounded number of vertices with several possible colors. Keeping one edge for each remaining type of constraint gives the required polynomial bound on $N$.

\section{The coloring rule}\label{construction}
We write $A\poly B$ for $A\le D^{O_k(1)}B$ when both sides are nonnegative. Before we fix the outer size $m$, the implicit constants and powers in this notation are independent of $m$. We may require $m$ to exceed finitely many polynomial bounds in $D$. After the choice of $m$, a positive tolerance is called inverse polynomial if its reciprocal is at most $D^{O_k(1)}$. We use $u_b$ for the uniform law on $b$ points, $(a)_j=a(a-1)\cdots(a-j+1)$, and $e_j$ for the elementary symmetric polynomial of degree $j$, with $e_0=1$.

\subsection{What is needed from the template}
For a probability vector $x$ on $C$, $f_c(x)$ is the success probability of a pure completion under $h$ independent draws from $x$. For any fixed root type, pure or mixed, its success probability $p$ satisfies
\begin{equation}\label{lip}
 |p(x)-p(x')|\le h\|x-x'\|_1.
\end{equation}
Indeed, change the law of one coordinate at a time. At each step the conditional success probabilities lie in $[0,1]$.

\begin{prop}\label{template}
There is a template with $2\le q\poly1$ colors, partitioned into $s_0$ nonempty groups $C_i$, with the following properties.
\begin{enumerate}
\item[(i)] $f_c(u)=\alpha$ for every $c$. In a successful pure completion all free colors are distinct and avoid $c$. At $u$ every mixed root succeeds with probability at least $\alpha+1/(Dq^h)$.
\item[(ii)] For some $\eta_0>0$ and $K\ge1$ with $1/\eta_0,K\poly1$, if $0\le\eta\le\eta_0$ and $f_c(x)\ge\alpha-\eta$ whenever $x_c>0$, then
\begin{equation}\label{stability}
 \|x-u\|_1\le K\eta.
\end{equation}
\item[(iii)] For every ordered pair $v\ne w$ there are $c$ and $z\in C^{h-1}$ with
\begin{equation}\label{test}
 P_c(v,z)=1,\qquad P_c(w,z)=0 .
\end{equation}
Any permutation of the colors preserving all the pure completion rules is an automorphism of the template.
\item[(iv)] For every probability vector $x$, the averages $F_i(x)=|C_i|^{-1}\sum_{c\in C_i} f_c(x)$ satisfy
\begin{equation}\label{sumroot}
 \sum_i F_i(x)^{1/h}\le s_0\alpha^{1/h}
\end{equation}
\end{enumerate}
\end{prop}

The restriction to positive coordinates in (ii) is essential. A coloring of a small subgraph need not use all the colors, and a color that does not occur supplies no degree inequality. The proof of (ii) on the boundary of the simplex occupies Section~\ref{outer}.

\subsection{The inner colors}\label{inner}
For $0<\beta=a'/b<1$ in lowest terms, let the colors form $\Z/b\Z$ and let $J_c=\{c,c+1,\ldots,c+b-a'-1\}$. On $\ell+1$ entries allow every multiset with all multiplicities below $\ell$. If a color $c$ occurs at least $\ell$ times, the entry left after removing $\ell$ copies must lie outside $J_c$. This is the cyclic codegree construction of Gao et al.\ \cite[Claim 2.3]{GPRS} up to the choice of cyclic order. The interval argument below gives a quantitative form of the coprime case in Tang and Zhou \cite[Lemma 2.1 and Section 2.4]{TZ}.

For a law $\nu$ on the inner colors, the scores $p_c=1-\nu(J_c)$ average to $\beta$. If $\nu_c=0$, moving the start from $c$ to $c+1$ cannot decrease the interval mass. It follows that some positive color has score at most $\beta$. If all positive colors have score at least $\beta-\eps$, the same holds at every start. Since the sum of the deviations is zero, $|p_c-\beta|\le b\eps$. Subtracting the masses of consecutive intervals gives
\begin{equation}\label{interval}
 |\nu_c-\nu_{c+b-a'}|\le 2b\eps,\qquad
 \|\nu-u_b\|_1\le2b^3\eps .
\end{equation}
The second inequality follows because addition of $b-a'$ visits every color in at most $b$ steps.

A mixed root excludes fewer than $b-a'$ extra colors. If $b-a'=1$, only a monochromatic edge fails. Otherwise, for $\ell\ge3$ at most one color can already occur $\ell-1$ times. For $\ell=2$ at most two colors can cause failure. When $b-a'=2$ two distinct colors cannot each be the successor of the other since $b\ge3$. This proves the strict inequality in all cases. Finally the sets of interval starts containing $v$ and $w$ are different cyclic intervals of equal length for $v\ne w$, which gives \eqref{test} in both directions.

For $h=1$ use this rule with $\beta=\alpha$ and one group of $q=b=D$ colors. Equation \eqref{interval} gives (ii), and every decision outside the pure rules is automatic. The average of the pure scores is $\alpha$, so Proposition~\ref{template} follows in this case.

\subsection{Choosing the outer parameters}\label{parameters}
Suppose $h\ge2$. Tang and Zhou \cite[Section 6]{TZ} point out that two colors can both occur $\ell$ times when $2\ell\le k$. We put a restriction on the other entries whenever one group occurs $\ell$ times. All entries outside that group must occupy distinct blocks of a cyclic interval. This prevents a second such group. Distinct later parts also occur in the cyclic multipartite construction of Lin and Zhou \cite[Definition 3.1]{LZ}. Here we allow one additional vertex in the repeated group, with its color governed by the inner rule. This gives a rational correction to the degree.

Write $r=\alpha^{1/h}$ and $c_0=(h-1)/2$. We choose integers $B,g,m$ so that
\begin{equation}\label{mesh}
 1\le B\le2D,\qquad h\le g,\qquad t=Bg<m,\qquad
 0\le rm-B(g-c_0)\le12/m .
\end{equation}
We can make $m$ larger than any prescribed polynomial in $D$ while keeping it polynomially bounded. If $r=u'/v$ in lowest terms, take $B=2u'$ and $m=v(2g-h+1)$. Here $v^h=D$, and $g$ can be increased as needed.

If $r$ is irrational, take $B=1$. For a large integer $Q$, two of the $Q+1$ fractional parts of $jr$, $0\le j\le Q$, lie in one of the $Q$ equal subintervals of $[0,1)$. Subtraction and reduction give $p/d$ with $d\le Q$ and $|r-p/d|\le1/(dQ)$. Since $r$ is irrational,
\[
 \frac1{Dd^h}\le |r^h-(p/d)^h|\le\frac{h2^{h-1}}{dQ}.
\]
Thus $d^{h-1}\ge Q/(h2^{h-1}D)$, and a polynomial choice of $Q$ suffices. Among $d\le m<2d$, the fractional parts of $mp/d+c_0$ form a translated mesh of step $1/d$. Choose one in $[3/d,4/d]$. Replacing $mp/d$ by $mr$ changes the value by at most $2/d$. Taking $g=\lfloor rm+c_0\rfloor$ proves \eqref{mesh} since $6/d\le12/m$. In both cases the size restrictions follow for large $m$ from $r\ge 1/D$ and $1-r\ge1/(hD)$.

Set $s=t/m$ and choose the parameter of the inner rule to be
\begin{equation}\label{beta}
 \beta=\frac{\alpha-(g)_h(B/m)^h}{(h/m)(g)_{h-1}(B/m)^{h-1}}.
\end{equation}
The numerator is positive because $(g)_h<(g-c_0)^h$ by the strict arithmetic-geometric mean inequality. It is at most $D^{O_k(1)}m^{-2}$. Indeed, replacing $r$ by $B(g-c_0)/m$ costs at most $12h/m^2$ in its $h$th power by \eqref{mesh}, and $(g-c_0)^h-(g)_h$ has degree at most $h-2$ in $g$. Each factor $(g-j)B/m$, $0\le j<h$, is at least $r/2$ for large $m$. The denominator in \eqref{beta} is therefore at least $h(r/2)^{h-1}/m$. Writing $\beta=a'/b$ in lowest terms gives
\begin{equation}\label{betabound}
 0<\beta\poly m^{-1},\qquad
 b\le Dh(g)_{h-1}B^{h-1}\le hDm^h ,
\end{equation}
by clearing $Dm^h$. In particular $\beta<1$ for our choice of $m$.

\subsection{The two levels}\label{levels}
The colors are pairs $(i,c)\in\Z/m\Z\times\Z/b\Z$. The group $C_i$ consists of all colors with first coordinate $i$, so $q=mb$. For each $i$ partition the window
\[
 W_i=\{i+1,\ldots,i+t\}\pmod m
\]
into $g$ blocks of size $B$. The partitions may differ between windows. We will specify the required property of the partitions in Lemma~\ref{blocks}.

Allow a multiset of $k$ colors precisely in the following three cases.
\begin{enumerate}
\item[(a)] Every group occurs fewer than $\ell$ times.
\item[(b)] There are $\ell$ entries in group $i$ and one in each of $h$ distinct blocks of $W_i$.
\item[(c)] There are $\ell+1$ entries in group $i$ whose inner colors obey the rule of Section~\ref{inner}, and one entry in each of $h-1$ distinct blocks of $W_i$.
\end{enumerate}
In (b) and (c) the repeated group is unique. For a probability vector $x$ on the colors, let $X_i=\sum_c x_{(i,c)}$ and let $\nu_i$ be its conditional law in group $i$, arbitrary when $X_i=0$. Write $y_i=(y_{i1},\ldots,y_{ig})$ for the sums of the $X_j$ over the blocks of $W_i$. Counting the orders of the free entries gives
\begin{align}
 f_{(i,c)}(x)&=h!\big[e_h(y_i)+X_i e_{h-1}(y_i)(1-\nu_i(J_c))\big], \label{pure}\\
 F_i(x)&=h!\big[e_h(y_i)+\beta X_i e_{h-1}(y_i)\big]. \label{mean}
\end{align}
In particular $F_i$ depends only on $X$. At uniformity each block has mass $B/m$, so \eqref{beta} gives $f_{(i,c)}(u)=\alpha$. The distinctness assertion in Proposition~\ref{template}(i) follows from (b), (c) and $c\in J_c$.

For a mixed root within one group, the coefficient of the inner success probability in \eqref{pure} is positive at $u$, and the inner probability is strictly larger than $\beta$. For a root meeting at least two groups, it suffices that the $h$ new groups avoid all the occupied groups and each other. Its success probability at $u$ is at least
\[
 1-\big(h\ell+\tbinom h2\big)/m>\alpha
\]
for large $m$. All probabilities at $u$ are multiples of $1/q^h$, so the strict gaps are at least $1/(Dq^h)$.

\subsection{Distinguishing colors and recovering the template}\label{symmetry}
For colors in the same group, use the inner test in Section~\ref{inner} and choose the other $h-1$ entries in different blocks of its window. For colors in different groups $i,j$, choose $a$ with $i\in W_a$ and $j\notin W_a$. Such an $a$ exists because the sets of starts whose windows contain $i$ and $j$ are different cyclic intervals of the same length. Choose $h-1$ further entries from distinct blocks of $W_a$ avoiding the block of $i$. Use a pure root in group $a$. If $j=a$, use the second color itself as the root color, so that (c) fails by monochromaticity. This proves \eqref{test}.

For two root colors $v,w$ let $\Delta(v,w)$ be the probability that $P_v$ and $P_w$ differ on the same $h$ independent uniform colors. Within a group, disagreement is possible only through (c), which succeeds with probability at most $h\beta/m$ for either color. For different groups $i,j$, fix an index in $W_i\setminus W_j$. Prescribe that index for the first free group and choose the others from distinct remaining blocks in $W_i$. The probability of this event is
\[
 \frac1m(g-1)_{h-1}(B/m)^{h-1}\ge \frac1m(r/2)^{h-1}.
\]
Rule (b) succeeds for $i$ and fails for $j$. Subtracting the probability of (c) for $j$ leaves more than $2h\beta/m$ by \eqref{betabound} for large $m$. Thus $\Delta$ determines the partition into groups.

A permutation preserving the $P_c$ preserves $\Delta$ and hence permutes the groups. In (b) the exterior condition is determined by testing any pure root in $C_i$. In (c) a given exterior tuple passes the block condition exactly when some pure root in $C_i$ and some extra color there give success, since $\beta>0$. Once this condition holds, the inner decision is read from the pure tests whenever some color occurs $\ell$ times. Every other inner multiset passes. The remaining decisions depend only on group multiplicities. This proves Proposition~\ref{template}(iii).

\section{Stability of the group sizes}\label{outer}
The partitions must detect vectors with positive and negative coordinates, even if the degree inequalities are available only on an unknown subset of starts. For $z\in\R^m$ define
\[
 Q_i(z)=\sum_{j\in W_i}z_j^2,\qquad
 U_i(z)=\sum_{\text{blocks }A\text{ of } W_i}\Big(\sum_{j\in A} z_j\Big)^2 .
\]
\begin{lemma}\label{blocks}
One can choose the partitions so that for every $z\in\R^m$ and every set $I$ of starts,
\begin{equation}\label{frame}
 \sum_{i\in I} U_i(z)\ge\sum_{i\in I}Q_i(z)-C B^2m^{5/6}\|z\|_2^2
\end{equation}
with an absolute constant $C$, provided $m$ is sufficiently large in terms of a fixed power of $B$.
\end{lemma}
For $B=1$ this is immediate. The proof for general $B$ appears in Appendix~\ref{append}. We choose the partitions in Lemma~\ref{blocks} and use them for the rest of the proof.

\subsection{A tangent inequality with a variance term}
Write $w_i=\sum_{j\in W_i} X_j$ and $V_i=\sum_{a=1}^g(y_{ia}-w_i/g)^2$. Put
\[
 a_0=\frac{(g)_h}{g^h},\qquad a_1=\frac{h(g)_{h-1}}{g^{h-1}},
 \qquad b_1=\frac{a_1\beta}{a_0},\qquad
 H(w,v)=a_0w^{h-1}(w+b_1v).
\]
Maclaurin's inequalities for normalized elementary symmetric means \cite[(1.3)]{Tao} give
\begin{equation}\label{mac}
 F_i\le H(w_i,X_i)-a_0 w_i^{h-2}V_i .
\end{equation}
Indeed $e_2(y_i)/\binom g2=(w_i/g)^2-V_i/(g(g-1))$. For $w_i>0$ this bounds $h!e_h(y_i)$ by
\[
 a_0w_i^h\left(1-\frac{gV_i}{(g-1)w_i^2}\right)^{h/2}
 \le a_0w_i^h-a_0w_i^{h-2}V_i .
\]
Use $e_{h-1}(y_i)\le\binom g{h-1}(w_i/g)^{h-1}$ for the other term of \eqref{mean}. If $w_i=0$, all block masses vanish and \eqref{mac} follows by continuity.

The function $H^{1/h}$ is a weighted geometric mean of two linear forms times a constant. Its tangent at $(s,1/m)$ is an upper bound, by the weighted arithmetic-geometric mean inequality applied to $w/s$ and $(w+b_1v)/(s+b_1/m)$. Write
\[
 z_i=X_i-1/m,\qquad D_i=w_i-s=\sum_{j=1}^t z_{i+j},\qquad L_i=D_i+\lambda z_i .
\]
Since $H(s,1/m)=\alpha$, the tangent inequality reads
\begin{equation}\label{tangent}
 F_i^{1/h}\le r+A L_i,\quad
 A=\frac rh\left(\frac{h-1}{s}+\frac1{s+b_1/m}\right),\quad
 \lambda=\frac{b_1s}{hs+(h-1)b_1/m}.
\end{equation}
In particular $A,1/A\poly 1$ and $0<\lambda\poly1/m$. The sum of the $L_i$ is zero, so \eqref{tangent} proves \eqref{sumroot}.

\subsection{Excluding missing groups}\label{boundary}
Suppose $I=\{i:X_i>0\}$ and $F_i\ge\alpha-\eta$ for $i\in I$, with $0\le\eta\le m^{-2}$. We first control the distribution of $I$ around the cycle. Among $h$ draws in $W_i$, the event that the first two occupy the same block has unconditional probability $w_i^{h-2}U_i(X)$. Since $X$ is nonnegative, $U_i(X)\ge Q_i(X)$. The second term in \eqref{mean} is at most $h\beta$. Hence
\[
 w_i^h\ge\alpha-\eta-h\beta+w_i^{h-2}Q_i(X)\quad(i\in I).
\]
Let $r_-=(\alpha-\eta-h\beta)^{1/h}$. For large $m$, $r_-\ge r/2$ and $0\le r-r_-\poly1/m$, by \eqref{betabound} and the mean value theorem. Using the upper bound $h$ on the derivative of $w^h$ on $[0,1]$ gives
\begin{equation}\label{collision}
 w_i\ge r_-+cQ_i(X),\qquad c=(r/2)^{h-2}/h .
\end{equation}
This holds at every start. Indeed, in shifting a window from the preceding active start to a missing start, only zero coordinates leave, and each entering coordinate $X_j$ contributes at least $cX_j^2$.

Summing \eqref{collision} over all starts gives $ct\sum_j X_j^2\le m(s-r_-)$. As $|s-r|\poly1/m$ and $s\ge r/2$, we get
\begin{equation}\label{mass}
 \sum_j X_j^2\poly m^{-1},\qquad \|X\|_\infty\poly m^{-1/2}.
\end{equation}
For each $j$, the starts of windows containing $j$ form the interval $\{j-t,\ldots,j-1\}=W_{j-t-1}$ of mass at least $r/2$. By Cauchy--Schwarz and \eqref{mass}, at least $c_1m$ of these starts lie in $I$, where $1/c_1\poly1$. Choose $m$ large enough that $CB^2m^{-1/6}\le c_1/2$ in \eqref{frame}. Applying \eqref{frame} to $z$ yields
\begin{equation}\label{capture}
 \frac{c_1}2m\|z\|_2^2\le\sum_{i\in I}U_i(z)
 =\sum_{i\in I}\left(V_i+\frac{D_i^2}{g}\right).
\end{equation}
The equality follows by centering the block sums first at $w_i/g$ and then at $B/m$.

On $I$ we retain the variance term in \eqref{mac}. Since $w_i\ge r/2$, $a_0$ is bounded below by a positive constant depending only on $h$, and $\alpha/2\le F_i\le H(w_i,X_i)\le1+h$, the mean value theorem applied to $v^{1/h}$ and \eqref{tangent} give
\begin{equation}\label{penalty}
 L_i\ge c_2 V_i-C_2\eta\quad(i\in I),\qquad 1/c_2,C_2\poly1.
\end{equation}
More explicitly, $H^{1/h}-F_i^{1/h}\ge a_0(r/2)^{h-2}V_i/[h(1+h)^{1-1/h}]$ and $F_i^{1/h}\ge r-2\eta/\alpha$. If $i\notin I$ and $j$ is the preceding active start, then $D_i\ge D_j$ and $z_i-z_j=-X_j$. Thus $L_i\ge-C_2\eta-\lambda\|X\|_\infty$.

Write $e=|I^c|$ and $T=C_2m\eta+e\lambda\|X\|_\infty$. As $\sum_i L_i=0$, the negative parts sum to at most $T$ and \eqref{penalty} gives
\[
 \sum_i |L_i|\le 2T,\qquad c_2\sum_{i\in I}V_i\le T,\qquad
 \sum_iD_i^2\le8T+2\lambda^2\|z\|_2^2 .
\]
For the last bound use $D_i=L_i-\lambda z_i$ and $|L_i|\le2$ for large $m$. Every missing index contributes $1/m^2$ to $\|z\|_2^2$. Consequently \eqref{capture}, \eqref{mass} and $\lambda\poly1/m$ imply
\begin{equation}\label{absorb}
 m\|z\|_2^2\poly m\eta+m^{1/2}\|z\|_2^2 .
\end{equation}
The implicit power of $D$ in \eqref{absorb} is independent of $m$. Indeed, if the multiplier in \eqref{absorb} is $P(D)$, then $m\ge4P(D)^2$ makes the last term at most $m\|z\|_2^2/2$. Fix $m\poly1$ satisfying all these requirements as in Section~\ref{parameters}. We obtain $\|z\|_2^2\le C_3\eta$ with $C_3\poly1$, so $\eta\le(2C_3m^2)^{-1}$ excludes every missing index.

\subsection{From full support to a linear estimate}\label{fourier}
With $I$ full, $\sum_i|L_i|\le2C_2m\eta$. The map $z\mapsto L$ has eigenvectors $(\zeta^i)_{i=0}^{m-1}$ for $\zeta^m=1$. These form an orthogonal basis by summing geometric series. The constant eigenvalue is $t+\lambda$. For $\zeta\ne1$,
\begin{align}
 \abs{\lambda+\sum_{j=1}^t\zeta^j}
 &=\frac{|\lambda+(1-\lambda)\zeta-\zeta^{t+1}|}{|1-\zeta|}\notag\\
 &\ge\frac{1-|\lambda+(1-\lambda)\zeta|}{|1-\zeta|}
 \ge\frac{\lambda(1-\lambda)}2|1-\zeta|. \label{eigen}
\end{align}
The last step uses $1-|\lambda+(1-\lambda)\zeta|^2=\lambda(1-\lambda)|1-\zeta|^2$. We have $0<\lambda<1/2$ for large $m$ and $1/\lambda\poly1$ by \eqref{tangent}, $\beta\ge1/b$ and \eqref{betabound}. Also $|1-\zeta|\ge2\sin(\pi/m)\ge4/m$. Thus the inverse has polynomial Euclidean operator norm, and
\begin{equation}\label{linear}
 \|X-u_m\|_1\le\sqrt m\,\|z\|_2\poly\|L\|_1\poly\eta .
\end{equation}

To finish Proposition~\ref{template}, suppose $f_{(i,c)}(x)\ge\alpha-\eta$ for every positive color. In each active group a positive inner color has score at most $\beta$ by Section~\ref{inner}. Equations \eqref{pure} and \eqref{mean} then give $F_i\ge\alpha-\eta$ on $I$. By \eqref{linear} all groups occur and $|F_i-\alpha|\poly\eta$, the latter by \eqref{lip} applied with inner laws uniform. The coefficient $h!X_i e_{h-1}(y_i)$ in \eqref{pure} is at least $h(r/2)^{h-1}/m$ at $u_m$. It is itself the probability of exactly one entry in $i$ and the others in distinct window blocks. By \eqref{lip} it stays above half this bound for sufficiently small inverse polynomial tolerance. Subtracting \eqref{mean} from \eqref{pure} now gives
\[
 \big[\beta-(1-\nu_i(J_c))\big]_+\le\frac{|F_i-\alpha|+\eta}{h!X_i e_{h-1}(y_i)}
 \poly\eta\qquad(\nu_i(c)>0),
\]
where $[v]_+=\max(v,0)$. Using \eqref{interval} in every group yields
\[
 \|x-u\|_1\le\|X-u_m\|_1+\sum_i X_i\|\nu_i-u_b\|_1\poly\eta .
\]
All restrictions on $\eta$ allow an inverse polynomial $\eta_0$. This proves (ii) and completes Proposition~\ref{template}.\qed

\section{Fixing the colors on a small set}\label{sample}
We now use only the four properties of Proposition~\ref{template}. We give a slightly stronger version of the coloring assertion in Theorem~\ref{structure}. It suffices to bound the average degree on every large product of root sets.

For $H$ on $n$ vertices, let $\B=S_1\times\cdots\times S_\ell$ with $S_j\subseteq V(H)$, and let $\B^*$ denote its tuples with distinct entries. The sides may overlap. When $\B^*$ is nonempty, put
\[
 g_H(\B)=\frac{h!}{n^h|\B^*|}\sum_{(v_1,\ldots,v_\ell)\in\B^*}
 d_H(\{v_1,\ldots,v_\ell\}).
\]
Throughout Sections~\ref{sample} and~\ref{global} assume that every induced subgraph of order at most $N$ is colorable and that, for $L=2hq$,
\begin{equation}\label{box}
 g_H(\B)\ge\alpha-L/n\qquad\text{whenever }\min_j|S_j|\ge\sigma n .
\end{equation}
We will choose $1/\sigma$, $N$ and a lower threshold for $n$ polynomial in $D$, with $\sigma n\ge\ell$. The minimum degree condition of Theorem~\ref{structure} implies \eqref{box}.

\begin{lemma}\label{pin}
Fix an inverse polynomial $0<\xi\le1/(2q)$. For suitable $p,1/\sigma\poly1$, if $N\ge p$ and $n$ exceeds a polynomial threshold, there is a set $A$ with a reference coloring using each color $kq$ times such that
\begin{enumerate}
\item every valid coloring of $H[A]$ agrees with the reference coloring up to an automorphism of $\T$,
\item for each color $v$, at least $(1/q-\xi)n$ vertices $a$ can only receive $v$ in any coloring of $H[A\cup\{a\}]$ extending the reference coloring.
\end{enumerate}
In the second assertion we assume $N\ge |A|+1$, so that an extension exists by the first assertion.
\end{lemma}

\begin{proof}
We first choose a sample whose color classes and neighborhoods can be compared with those in $H$. The neighborhood comparison must hold even if the vertices specifying the neighborhoods are chosen after the sample has been colored.

\smallskip\noindent\emph{Sampling.}
Let $\tau>0$ be a small inverse polynomial to be chosen below. Take $\sigma\le\tau/8$ and $L/n\le\tau/8$. Define $B(v_1,\ldots,v_k)$ to be $\alpha-\one_{\{\{v_1,\ldots,v_k\}\in E(H)\}}$ on distinct tuples and zero otherwise. On independent uniform draws from $V(H)$, every box satisfies
\begin{equation}\label{boxmean}
 \E\left[B(v_1,\ldots,v_k)\prod_{j=1}^\ell\one_{S_j}(v_j)\right]\le\tau/4 .
\end{equation}
Indeed, if some side is small its proportion bounds the expression. Otherwise the expression equals
\[
 \frac{|\B^*|}{n^\ell}\left(\alpha\frac{(n-\ell)_h}{n^h}-g_H(\B)\right),
\]
which is at most $L/n$ by \eqref{box}.

We claim that a sample $U$ of $p\poly1$ distinct vertices has the following two properties.
\begin{enumerate}
\item[(a)] The left side of \eqref{boxmean}, computed with independent draws from $U$, is at most $\tau$ for every choice of the sides in $U$.
\item[(b)] For any list of $kq^2$ vertices of $U$ and at most $q$ specified $(k-1)$-subsets of this list, the proportion of vertices completing \emph{every} specified subset to an edge differs by at most $\tau$ between $U$ and $V(H)$.
\end{enumerate}
We adapt the argument of Alon et al.\ \cite[Lemmas 6 and 7 in the linked version]{ADKK} for cuts of multidimensional arrays. We give the details for one-sided bounds and the simultaneous neighborhood tests in (b).

Take $p$ independent uniform draws. On the indices of the sample start with a maximizing box and replace its sides one at a time. Holding all other sides fixed, write $a(v)$ for the average of $B$ with $v$ in the current position, multiplied inside the average by the indicators of the other sides. The optimal side is $\{v:a(v)>0\}$. Estimate $a$ by averaging over $b_0=\lceil(8\ell/\tau)^2\rceil$ independent tuples of the other $k-1$ sample indices. The expected absolute error at each vertex is at most $1/\sqrt{b_0}$ by the variance bound. Some choice of tuples therefore has average absolute error at most $1/\sqrt{b_0}$ on the sample. Using the positive set of this estimate costs at most that much, since a wrong sign implies that the absolute error is at least $|a(v)|$.

The new side is specified on the entire population by the chosen tuples of indices and one bit for each tuple recording whether it met the other side restrictions at that step. The total loss is at most $\tau/8$. For concentration, enumerate the possible index lists and bit strings in advance. For each fixed description condition only on the draws at its specified positions, treating the bits as constants. This avoids conditioning on the event that the description was chosen.

We recall the bounded differences inequality \cite{McD}. If a function $Y$ of independent variables changes by at most $c_j$ when coordinate $j$ changes, then
\begin{equation}\label{mc}
 \Pr(|Y-\E Y|\ge a)\le2\exp\left(-2a^2/\textstyle\sum_j c_j^2\right)
\end{equation}
with the factor $2$ omitted for a one-sided bound. To see this, reveal the variables successively. The increments of the conditional mean have conditional mean zero and lie in intervals of lengths at most $c_j$. For a centered variable in an interval of length $c$, the second derivative of its log moment generating function is a variance under exponential tilting, at most $c^2/4$ by centering at the midpoint. Integrating twice gives the bound $t^2c^2/8$ on the log moment generating function. Iterating conditionally and applying Markov's inequality at $t=4a/\sum_j c_j^2$ gives \eqref{mc}.

For either (a) or (b), at most $M_0=\ell(k-1)b_0+kq^2$ positions are fixed. The conditional mean of the sample statistic differs from its population value by at most $2(kM_0+k^2)/p$. Only tuples touching fixed positions or repeating indices contribute to the bias. Changing any other draw changes the statistic by at most $2k/p$. Take $p\ge4kq^2$ so large that the bias is at most $\tau/8$ and
\begin{equation}\label{samplebound}
 2\left(2^{\ell b_0}p^{M_0}+p^{kq^2}(1+(kq^2)^{k-1})^q\right)
 \exp\left(-\frac{p\tau^2}{32k^2}\right)<\frac14 .
\end{equation}
Such a $p$ is polynomial because the logarithm of the prefactor is bounded by a polynomial in $D$ times $1+\log p$. Applying \eqref{mc} at $a=\tau/4$ and summing over the descriptions in \eqref{samplebound} proves the claim. Indeed the total error for (a), including \eqref{boxmean} and the replacement loss, is at most $\tau/4+\tau/8+\tau/4+\tau/8<\tau$. Repeated draws have probability at most $\binom p2/n<1/4$ for $n>4p^2$.

\smallskip\noindent\emph{Finding the representatives.}
Color $U$ and let $x$ be the vector of color proportions. Let $m_c$ be the proportion of all tuples in $U^k$ whose first $\ell$ colors equal $c$, whose colors are allowed, and which fail to be an edge, counting repeated vertices as failures. Applying (a) with each side the color class $c$ gives
\begin{equation}\label{errors}
 0\le m_c\le x_c^\ell(f_c(x)-\alpha)+2\tau.
\end{equation}
Indeed the probability of a repeated vertex is at most $k^2/p\le\tau$, and an edge in the box always has allowed colors.

Set $\theta=\tau^{1/(\ell+1)}$ and discard the colors with $x_c<\theta$. For $q\theta<1$ the remaining mass is positive. Renormalization changes $x$ by at most $2q\theta$ in $\ell^1$. By \eqref{errors} and \eqref{lip} all scores on the remaining support are at least $\alpha-(2+2hq)\theta$ after this change. Choose $\tau$ so that $(2+2hq)\theta\le\eta_0$ and $K(2+2hq)\theta<1/q$. By \eqref{stability} no color was discarded, as one zero coordinate would give distance at least $1/q$ from $u$. Hence
\begin{equation}\label{sampleclose}
 \|x-u\|_1+\max_c m_c\poly\theta
\end{equation}
by \eqref{stability}, \eqref{lip} and \eqref{errors}. In particular every class has at least $p/(2q)$ vertices for small enough $\tau$.

Choose $kq$ distinct representatives uniformly from each class, independently between classes. For a prescribed allowed edge on representative positions containing a pure root, the chance that it is missing is at most $(4q)^k\max_c m_c$. Indeed each assignment of actual vertices to the positions has probability at most $(4q/p)^k$, and at most $p^k\max_c m_c$ assignments fail, by ordering the pure root first.

For each $v\ne w$, fix $k-1$ distinct representative positions with colors $c,\ldots,c,z$ from \eqref{test}, with $\ell$ copies of $c$. The expected fraction of the color-$v$ class of $U$ failing this test is bounded by the same quantity. Here we draw an independent uniform vertex of that class, and repetitions are already counted in \eqref{errors}. By Markov's inequality and a union bound, it suffices that
\begin{equation}\label{pick}
 \left((kq^2)^k+4q^3/\xi\right)(4q)^k\max_c m_c<1
\end{equation}
to ensure that all prescribed pure edges are present and each test fails on at most a fraction $\xi/(4q)$ of its intended class. Equation \eqref{sampleclose} permits \eqref{pick} with $1/\tau$ polynomial. Fix these representatives as $A$.

For a fixed $v$, the intersection of its $q-1$ tests has sample frequency at least $x_v-\xi/4$ and thus population frequency at least $1/q-\xi$ by (b), taking $\tau$ and $\|x-u\|_1$ at most $\xi/4$. By \eqref{test}, passing these tests excludes every other color once $A$ is fixed.

\smallskip\noindent\emph{Uniqueness on $A$.}
In another coloring of $H[A]$, choose for each reference class $v$ a color $\phi(v)$ used there at least $k$ times. Every allowed pure pattern maps to an allowed pattern with a pure root, since it can be realized on distinct representatives of the chosen colors. If $y$ is the law of $\phi(V)$ for uniform $V$ on $C$, then $f_{\phi(v)}(y)\ge f_v(u)=\alpha$ for every $v$. Property (ii) at $\eta=0$ gives $y=u$, so $\phi$ is a permutation. Its action maps the finite set of allowed pure patterns into itself, hence onto itself. Property (iii) makes $\phi$ an automorphism of $\T$.

Undo $\phi$. Each class now has at least $k$ correctly colored representatives. For any representative of class $v$, realize the test for $v,w$ on $k-1$ correctly colored representatives avoiding that vertex. The required edge is present by construction, so the vertex cannot have color $w$. This holds for each $w\ne v$, proving uniqueness and the lemma.
\end{proof}

\section{Extending the coloring to every vertex}\label{global}
We continue under \eqref{box}. By Lemma~\ref{pin}, whenever we color a subgraph containing $A$ on at most $N$ vertices, we may apply a template automorphism to agree with the reference coloring. In this section all local colorings agree on $A$.

\subsection{Two lists of possible colors}
Let $D_0(v)$ be the colors available to $v$ on $H[A\cup\{v\}]$. Let $D_1(v)$ consist of those $c\in D_0(v)$ for which, for every set $S$ of at most $k-1$ further vertices, there is a coloring of $H[A\cup\{v\}\cup S]$ giving $v$ color $c$. The extensions may depend on $S$. On $A$ use the prescribed singleton lists.

For each $c\notin D_1(v)$ with $v\notin A$, fix one witnessing set $S_{v,c}$ where this extension fails, using the empty set when $c\notin D_0(v)$. For a set $U$ of at most $k$ vertices include all these witnesses for vertices of $U$. The enlarged set outside $A$ has size at most
\begin{equation}\label{witness}
 K_0=k+kq(k-1).
\end{equation}
Provided $N\ge |A|+K_0$, coloring the enlarged set together with $A$ gives a joint coloring on $U$ respecting all its $D_1$ lists. In particular every list is nonempty.

Choose a provisional color in $D_1(v)$ for each vertex and let $x$ be the vector of proportions. Put $\delta_j=n^{-1}|\{v:|D_j(v)|>1\}|$ for $j=0,1$, and $A_c=\{v:D_0(v)=\{c\}\}$. Lemma~\ref{pin} gives
\begin{equation}\label{provisional}
 |A_c|\ge(1/q-\xi)n,\qquad
 \delta_1\le\delta_0\le q\xi,\qquad \|x-u\|_1\le2q\xi .
\end{equation}
The last inequality follows by summing the deficits below $1/q$. Take $\sigma\le1/(2q)$ and choose $\xi$ so that $2hq\xi\le\alpha/2$. By \eqref{lip}, $F_i(x)\ge\alpha/2$ for all $i$.

\subsection{Bounding the number of vertices with several choices}
Let $g_c=g_H(A_c^\ell)$. Choose an ordered distinct root uniformly from $A_c$ and $h$ further vertices independently and uniformly from $V(H)$. The edge probability is $g_c$, and the expected value of $P_c$ on the provisional free colors is $f_c(x)$.

When all free vertices have singleton $D_1$ lists, the joint coloring from \eqref{witness} shows that an edge must pass the provisional test. The same conclusion holds when one free vertex has several $D_1$ choices and all other free vertices have singleton $D_0$ lists. Indeed, prescribe the provisional color of the former and extend to the other $k-1$ vertices by the definition of $D_1$. Repeated vertices always give zero edge indicator. Thus the only possible excess over $P_c$ occurs if two different free positions have, respectively, multiple $D_1$ and multiple $D_0$ choices. Independence and a union bound give
\begin{equation}\label{upperchoice}
 g_c\le f_c(x)+h(h-1)\delta_1\delta_0 .
\end{equation}

For at least one $c$ we can subtract $a_*\delta_1$ from the right side of \eqref{upperchoice}, where
\[
 a_*=\frac{(2q)^{1-h}}{q(q-1)}.
\]
Indeed if $\delta_1>0$, some fraction at least $\delta_1/(q(q-1))$ of the vertices have the same provisional color $v$ and a second available color $w$ in $D_1$. Use $c,z$ from \eqref{test} for this pair. Require the first free vertex to be in this fraction and each remaining free vertex to lie in the corresponding forced set $A_{z_j}$. This event has probability at least $a_*\delta_1$ by \eqref{provisional} and is disjoint from the preceding error event. The provisional test passes, yet the tuple cannot be an edge, since prescribing $w$ gives a valid local coloring in which the test fails.

Let $G_i$ be the average of the $g_c$ over $C_i$. On $[\alpha/2,1]$ the derivative of $v^{1/h}$ lies between $1/h$ and $2/\alpha$. Taking tangents at $F_i(x)$, using \eqref{sumroot} and $s_0,|C_i|\le q$, gives
\begin{align}
 \sum_iG_i^{1/h}
 &\le s_0\alpha^{1/h}+
 \left(\frac{2qh(h-1)}{\alpha}\delta_0-\frac{a_*}{qh}\right)\delta_1
 \notag\\
 &\le s_0\alpha^{1/h}-\kappa\delta_1,\qquad
 \kappa=\frac{a_*}{2qh} . \label{loss}
\end{align}
Here we choose $\xi$ small enough that $2q^2h(h-1)\xi/\alpha\le\kappa$ before applying Lemma~\ref{pin}. Its reciprocal can be polynomial. Equation \eqref{loss} implies that some $g_c\le\alpha$. Moreover \eqref{box} gives $G_i\ge\alpha-L/n$. For $n\ge2L/\alpha$ the mean value theorem gives
\begin{equation}\label{exception}
 n\delta_1\le \frac{2qL}{\alpha\kappa}\le B_*,
 \qquad B_*=\left\lceil\frac{2qL}{\alpha\kappa}\right\rceil .
\end{equation}

\subsection{One edge for each constraint}
Let $E_*$ be the vertices with several $D_1$ choices. Order the vertices arbitrarily. Record each edge in that order by writing the name of each vertex in $E_*$ and the unique $D_1$ color of each other vertex, using disjoint alphabets for names and colors. There are at most $(B_*+q)^k$ records. Keep one edge for each record. The set $U$ consisting of $E_*$ and all vertices of the retained edges has size at most $B_*+k(B_*+q)^k$. Include also $A$ and the witnesses for all excluded colors at the vertices of $U$. By \eqref{witness} it suffices to take
\begin{equation}\label{cutoff}
 N=\max\big\{p,\ (k-1)q+1,\ kq^2+K_0(1+B_*+(B_*+q)^k)\big\}.
\end{equation}
A coloring of this set respects the $D_1$ lists on $U$. Keep its colors on $A\cup U$ and assign the unique $D_1$ colors everywhere else. Every edge has exactly the color multiset of its retained representative. This proves global colorability. The bound in \eqref{cutoff} is polynomial since $k$ is fixed.

No monochromatic $k$-set is allowed by Proposition~\ref{template}(i), so the complete $k$-graph of order $(k-1)q+1$ belongs to \eqref{forbidden}. Edgeless graphs are colorable. Thus the family is nonempty and all its members contain an edge.

The argument also shows that every $\F$-free graph of sufficiently large order has a box with all sides of size at least $\sigma n$ and $g_H(\B)\le\alpha$. Indeed, failure of \eqref{box} supplies such a box, and otherwise \eqref{loss} does. In particular the upper bound in \eqref{sandwich} follows.

\section{Exact degrees and equality}\label{exact}
\subsection{The finite optimization}
For a coloring with proportions $x$ and an actual root of type $S$, let $p_S(x)$ be the success probability of its color rule under independent sampling. An ordered completion in $K_\chi$ must avoid the root and have distinct vertices. The union bound gives
\begin{equation}\label{mixed}
 p_S(x)-\frac{h\ell+\binom h2}{n}
 \le\frac{h!d_{K_\chi}(S)}{n^h}\le p_S(x).
\end{equation}
For a pure root both vertex restrictions hold automatically on success by Proposition~\ref{template}(i), so the upper bound is exact.

Round the $q$ class sizes to floors and ceilings of $n/q$ with sum $n$. The resulting law differs from $u$ by at most $q/n$ in $\ell^1$. Every complete host avoids $\F(\T,N)$ by restriction of its coloring. By \eqref{lip}, pure degrees in this host are at least $(\alpha-hq/n)n^h/h!$. For mixed roots, \eqref{mixed} and the gap $1/(Dq^h)$ in Proposition~\ref{template}(i) give degrees strictly above $\alpha n^h/h!$ once $n$ exceeds a polynomial bound. This proves the lower bound of \eqref{sandwich}.

Now let $H$ meet the minimum degree hypothesis of Theorem~\ref{structure}. The argument of Section~\ref{global} gives a coloring. In \emph{any} coloring one can align the colors on $A$, after which \eqref{provisional} forces at least $n/(2q)$ vertices of each color. In particular all pure root types occur. Since $H\subseteq K_\chi$, the degree bound implies $f_c(x)\ge\alpha-L/n$ for every $c$. Taking $n\ge L/\eta_0$ in \eqref{stability} gives
\begin{equation}\label{offset}
 \|x-u\|_1\le KL/n,\qquad R_0=\lceil KL\rceil .
\end{equation}
When $h!\delta_\ell(H)/n^h=\alpha$, the same argument with $\eta=0$ forces $x=u$ and hence $q\mid n$. Conversely, if $q\mid n$, the balanced complete host attains equality.

Every extremal graph now has a vector of class sizes $nu+d$ from \eqref{formula}. Conversely, for each vector in that formula the counts are integers summing to $n$, and at least $\ell$ for $n\ge q(R_0+\ell)$. By \eqref{lip} and \eqref{mixed} all mixed roots have normalized degree greater than $\alpha$ in the complete host whenever
\[
 n>Dq^h\big(hqR_0+h\ell+\tbinom h2\big).
\]
Some pure score is at most $\alpha$ by \eqref{sumroot}. Thus the minimum degree is exactly $\min_c f_c(nu+d)/h!$ in every candidate host. This proves \eqref{formula}. Completing an extremal graph can only increase its degrees and preserves admissibility, so its host must also attain the maximum. Condition \eqref{delete} is then necessary and sufficient for a spanning subgraph of this host to be extremal.

When $q\mid n$, the pure degrees are all tight. This forces every allowed edge with a pure root to be present. To see uniqueness, in a second coloring choose a color occurring at least $k$ times in each original class, possible for $n\ge kq^2$. The argument at the end of Lemma~\ref{pin} first identifies a template automorphism and then uses \eqref{test} to identify each individual vertex. This works on the entire vertex set since every allowed edge used in that argument has a pure root. No condition on the presence of the other allowed edges is needed beyond \eqref{delete}.

\subsection{The least period}
On a fixed residue class modulo $q$, each $d\in\mathcal D_j$ gives $q$ polynomials $f_c(nu+d)/h!$. After multiplication by $h!q^h$ they have integer coefficients, since their summands are products of $h$ factors $n+qd_v$. Each coefficient has absolute value at most
\[
 H_0=q^h(1+qR_0)^h .
\]
Every nonzero difference of two such scaled polynomials has all its real roots in $[-1-2H_0,1+2H_0]$. Indeed, for $|n|>1+2H_0$ the leading term in absolute value is at least $|n|^j$ for a difference of degree $j$, whereas the lower terms sum in absolute value to at most $2H_0\sum_{i<j}|n|^i<|n|^j$. Thus their ordering is fixed beyond a polynomial threshold, independently of the number of candidates. Equation \eqref{formula} selects one polynomial on each residue class from that point onward.

If $p$ is any eventual quasi-period, the polynomial on the zero class modulo $p$ agrees with $\alpha n^h/h!$ at all sufficiently large multiples of $pq$. The two polynomials are identical. The equality criterion in \eqref{sandwich} now gives $q\mid p$, by taking consecutive large multiples of $p$. Hence the least period is $q$.

\subsection{Optimizing the inner classes}\label{opt}
For $h=1$ the score of a pure root in a host with counts $b_j$ is $n-\sum_{j\in J_c}b_j$. Take
\[
 b_j=\lfloor(j+1)n/q\rfloor-\lfloor jn/q\rfloor,\qquad j\in\Z,
\]
periodically modulo $q$. By telescoping, every interval of $q-a$ colors has at most $\lceil(q-a)n/q\rceil$ vertices. The mixed degrees exceed $\alpha n$ for large $n$, so integrality and \eqref{sandwich} give $M(n)=\lfloor\alpha n\rfloor$. This completes Theorem~\ref{structure}, taking $n_0$ to dominate all the polynomial thresholds above. The exponents may be chosen uniformly for fixed $k$ since there are only finitely many $\ell$.\qed

For $h\ge2$, one can reduce the calculation from $q$ counts to $m$. Let $s_i$ be the integer size of group $i$ and $Y_i$ the vector of block sums of these sizes on $W_i$. For sufficiently large $n$,
\begin{equation}\label{reduced}
 M(n)=\max_{\substack{\sum_i s_i=n,\ s_i\in\Z\\ |s_i-n/m|\le bR_0}}
 \min_i\left(e_h(Y_i)+\lfloor\beta s_i\rfloor e_{h-1}(Y_i)\right).
\end{equation}
Indeed the average number of allowed inner choices, over the pure root colors in group $i$, is $\beta s_i$. The smallest such count is at most $\lfloor\beta s_i\rfloor$. The preceding telescoping construction with $s_i$ vertices and $b$ inner colors attains that bound simultaneously in all groups. Formula \eqref{pure} then gives \eqref{reduced}. The upper bound uses \eqref{offset} in an extremizer. For the reverse bound each inner class in the constructed host differs from $n/q$ by at most $R_0+1$, so \eqref{mixed} still makes all mixed degrees strictly larger than $\alpha n^h/h!$ above a polynomial threshold.

\section{An example with 25 colors}\label{example}
We give a small instance where the best outer sizes are not obtained by balanced rounding. Take $k=4$, $\ell=2$, $m=5$, $B=1$, $t=g=2$ and $\beta=1/5$. Then $q=25$, $\alpha=14/125$, and
\begin{equation}\label{five}
 F_i=2X_{i+1}X_{i+2}+\tfrac25X_i(X_{i+1}+X_{i+2}).
\end{equation}
We first verify Proposition~\ref{template} for these fixed parameters, since the general construction took $m$ large.

A root in two groups succeeds with probability at least $6/25$ by avoiding occupied and repeated groups. The within-group assertion follows from the inner rule. For different root groups the two events in (b) of Section~\ref{levels} are disjoint, each of probability $2/25$. Each event in (c) for a pure root has probability $4/125$. Thus between groups the disagreement is at least $2(2/25-4/125)=12/125$, whereas within a group it is at most $8/125$. This supplies the separation used in Section~\ref{symmetry}. The interval tests and the reconstruction from the pure rules in Section~\ref{symmetry} now apply, since $g=h$ and $\beta>0$.

If some group is missing, there is an active $i$ with $X_{i+1}=0$. Equation \eqref{five} gives $F_i\le(2/5)X_iX_{i+2}\le1/10<\alpha$. For $\eta<\alpha-1/10$ this is impossible when positive colors score at least $\alpha-\eta$. The tangent \eqref{tangent} has $\lambda=1/3$ and gives \eqref{sumroot}. Since support is full, \eqref{eigen} and the argument following it yield \eqref{stability} for small $\eta$. All four properties hold, so Sections~\ref{sample}--\ref{exact} apply with this fixed template.

For $n=25s+j$, $0\le j<25$, write $s_i=5s+u_i$, where the integer offsets sum to $j$. The objective in \eqref{reduced} is
\begin{equation}\label{fiveobj}
 \min_i\left(s_{i+1}s_{i+2}+\lfloor s_i/5\rfloor(s_{i+1}+s_{i+2})\right).
\end{equation}
For example, if $j=17$, balanced outer rounding gives three offsets $3$ and two offsets $4$. Some two consecutive offsets are $3$, so \eqref{fiveobj} gives $35s^2+36s+9$. The offsets $(5,2,3,4,3)$ give $35s^2+40s+11$ for large $s$.

For completeness, the following table gives $M(25s+j)=35s^2+A_js+C_j$ for all sufficiently large $s$.
\begin{center}\small
\begin{tabular}{c|rrrrrrrrrrrrr}
$j$&0&1&2&3&4&5&6&7&8&9&10&11&12\\\hline
$A_j$&0&0&0&6&6&12&12&12&18&18&24&24&24\\
$C_j$&0&0&0&0&0&1&1&1&2&2&4&4&4
\end{tabular}\par\medskip
\begin{tabular}{c|rrrrrrrrrrrr}
$j$&13&14&15&16&17&18&19&20&21&22&23&24\\\hline
$A_j$&30&30&36&36&40&42&46&48&52&54&58&60\\
$C_j$&6&6&9&9&11&12&15&16&19&20&23&25
\end{tabular}
\end{center}
Here are full details of the finite calculation. For $(c,a,b)=(u_i,u_{i+1},u_{i+2})$ the linear and constant coefficients of the $i$th expression in \eqref{fiveobj} form the pair
\[
 \left(6(a+b)+10\lfloor c/5\rfloor,\ ab+\lfloor c/5\rfloor(a+b)\right).
\]
Write $P(u)$ for the least of the five pairs in lexicographic order. The boundedness of the offsets in \eqref{reduced} allows us to compare pairs in this order. To avoid choosing a search radius, start with $v_i=\lfloor(i+1)j/5\rfloor-\lfloor ij/5\rfloor$, and let $2\lambda_0$ be the first component of $P(v)$. Any vector at least as good must satisfy
\[
 e_i=u_i+3u_{i+1}+3u_{i+2}-\lambda_0\ge0,\qquad
 \sum_i e_i=7j-5\lambda_0,
\]
since $5\lfloor u_i/5\rfloor\le u_i$. The circulant matrix $R$ with first row $(-26,51,-75,72,9)$ and successive rows shifted one place to the right satisfies $R(I+3S+3S^2)=217I$, where $(Su)_i=u_{i+1}$. Thus the following loop uses only integers.
\begin{quote}\small
\begin{verbatim}
best = P(v)
for each ordered 5-tuple e of nonnegative integers of sum 7j-5*lambda0:
    w = R * (e + lambda0 * (1,1,1,1,1))
    if every coordinate of w is divisible by 217:
        best = max(best, P(w/217))      # lexicographic maximum
(Aj,Cj) = best
\end{verbatim}
\end{quote}
Each recovered integer vector has sum $j$, and every such fixed vector gives a legitimate host for all sufficiently large $s$ by balancing the inner sizes as in Section~\ref{opt}. The loop tests $\sum_{j=0}^{24}\binom{7j-5\lambda_0(j)+4}{4}=269{,}340$ tuples. This calculation is used only for the table.

\appendix
\section{Partitions of the cyclic windows}\label{append}
\begin{proof}[Proof of Lemma~\ref{blocks}]
We may suppose $B\ge2$. Lift each window to $[i+1,i+t]$ in the integer interval $[0,2m-1]$, $0\le i<m$, and repeat $z$ periodically. Divide this interval into consecutive segments of length $d$, where $d$ is a multiple of $B$ in $[m^{1/3},2m^{1/3}]$, with a possible short final segment. We may take $d\ge\max(6,2B)$. For each window and each length-$d$ segment it contains, partition that segment independently and uniformly into blocks of size $B$. Partition the leftover positions of the window arbitrarily into blocks of size $B$, possible since $B$ divides $d$ and $t$.

When lower bounding the block energy, ignore the blocks of leftover positions. The total coordinate energy lost this way, over all windows, is at most $4d\|z\|_2^2$. Indeed, any leftover position is within $d$ positions of one of the two endpoints, and each lifted position is among the first or last $d$ positions of at most $2d$ windows. There are two copies of each coordinate.

Fix one full segment and a unit vector $v\in\R^d$. In one random partition on this segment the excess of the sum of squared block sums over one is
\[
 Y=\sum_{a\ne b}v_a v_b J_{ab},\qquad
 J_{ab}=\one_{\{a,b\text{ are in the same block}\}} .
\]
For $p_0=(B-1)/(d-1)$, $\E Y=p_0((\sum_a v_a)^2-1)\ge-p_0$. We claim
\begin{equation}\label{var}
 \operatorname{Var}Y\le C B^4/d .
\end{equation}
For two pairs using $j=2,3,4$ distinct positions the absolute covariances are at most $C B^4d^{1-j}$. For $j=2$ use $\operatorname{Var}J_{ab}\le p_0$. For $j=3$ the joint probability is $(B-1)(B-2)/((d-1)(d-2))$. For $j=4$, conditional on the first pair sharing a block, the second pair shares a block with probability
\[
 \frac{(B-2)(B-3)+(d-B)(B-1)}{(d-2)(d-3)}
 =p_0+\frac{2(d-B)}{(d-1)(d-2)(d-3)} .
\]
Multiplying the difference by $p_0$ gives the required covariance estimate. The sums of absolute coefficient products for the three cases are bounded, respectively, by constant multiples of
\[
 \left(\sum_a v_a^2\right)^2,\qquad
 \sum_a v_a^2\left(\sum_b|v_b|\right)^2,\qquad
 \left(\sum_a|v_a|\right)^4 .
\]
These are at most $1,d,d^2$, proving \eqref{var}.

Write $Y_-=\max(0,-Y)$. We have $0\le Y_-\le1$ and $\E Y_-\le p_0+\sqrt{\operatorname{Var}Y}\le C B^2/\sqrt d$. For this segment and $v$, sum $Y_-$ over all windows containing the segment. By independence and \eqref{mc}, the chance that the sum exceeds its expectation by $m/\sqrt d$ is at most $\exp(-2m/d)$. Bounding the sum of the negative parts controls the loss on \emph{every} subset of windows at once.

On the unit sphere of each segment take a $1/d$-net of size at most $(1+2d)^d$. A maximal separated set has this bound by comparing disjoint balls of radius $1/(2d)$ with a ball of radius $1+1/(2d)$. The probability of any failure on these nets is at most
\[
 2m(1+2d)^d\exp(-2m/d)<1
\]
for sufficiently large $m$, since $d\le 2m^{1/3}$. Fix partitions for which none fails. Each quadratic form defining $Y$ has operator norm at most $B+1$ by Cauchy--Schwarz on each block. Taking the negative part is $1$-Lipschitz, so passing from a net point to any unit vector costs at most $2(B+1)m/d$ in the sum.

By homogeneity the total loss on a segment is at most $C B^2m/\sqrt d$ times the squared norm of its restricted vector. Summing these squared norms gives at most $2\|z\|_2^2$. Adding the boundary loss $4d\|z\|_2^2$ proves \eqref{frame}.
\end{proof}

\smallskip\noindent\textbf{Use of AI.}
ChatGPT was used to develop and check the proofs, to write and revise the manuscript, and to implement and run the finite calculations. The author has personally checked and understood parts of the work. The main theorems are independent of the numerical table in Section~\ref{example}.

\end{document}